%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\kiwirunningheads

\newtheorem{gaplemma}{Lemma}

\kiwititle{Walks with the same covariance}{Increasing subsequences of walks with the same covariance}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
For a centered random walk in dimension at least two with finite positive definite covariance, the longest coordinatewise increasing subsequence has length $n^{\gamma+o(1)}$ almost surely and in expectation. The exponent is the same for strict and weak orders and depends only on the covariance. It equals the largest Hausdorff dimension of a time set on which Brownian motion with that covariance is strictly increasing in every coordinate. On $2^m$ Gaussian samples the error in the exponent is $O_\Sigma((\log m)/m)$.
Exponential moments give polylogarithmic bounds on the error factor.
We obtain compact maximizing sets with prescribed separation, continuity
in the covariance and extensions to cone orders.
\end{abstract}
\maketitle

\input{argument}
\input{references}

\end{document}

%% file: argument.tex
\section{Introduction}

Two walks can have very different probabilities of a tie in a
coordinate. We show that even the distinction between allowing ties
and forbidding them disappears at the level of the growth exponent.
For centered walks the entire dependence of that exponent on the
increment law is through its covariance.

Consider a walk $S$ in dimension $d\ge2$ with iid increments of mean zero and finite positive definite covariance matrix $\Sigma$. No further moment or lattice assumption is imposed unless specified.

Let $B$ be Brownian motion on $[0,1]$ with covariance $\Sigma$ per unit time. For $m\ge0$ let $A_m(B)$ be the largest number of distinct closed dyadic cells of length $2^{-m}$ from which one can choose one time each, in increasing order, so that the chosen values are coordinatewise nondecreasing (adjacent cells may use their common endpoint twice). Put $a_m=\mathbb E A_m(B)$ and $\gamma=\gamma(\Sigma)=\lim_m m^{-1}\log_2 a_m$.
Part I proves that the limit exists.

Write $L_n^-$ and $L_n^+$ for the longest strict and weak subsequence lengths respectively. A walk subsequence is weakly increasing if $S_{i_1}\le S_{i_2}\le\cdots$ coordinatewise with $i_1<i_2<\cdots$, and strictly increasing if every coordinate increases strictly; $L_n^\pm$ are taken over $S_0,\ldots,S_{n-1}$.

Angel, Balka and Peres~\cite[Question 5.2]{ref1} ask how fast the
longest weakly increasing subsequence grows for simple walk in dimension
$d\ge2$. Can one improve the planar greedy exponent $1/3$? Can one
choose upper exponents $C_d$ tending to zero? Balka and
Peres~\cite[Question 1.10]{ref2} and Angel, Balka, Máthé and
Peres~\cite[Question 1.8]{ref3} ask for the supremal Hausdorff dimension
of sets on which standard Brownian motion is coordinatewise nondecreasing.
We identify that dimension with the walk exponent.

\begin{theorem} For either choice of order,
\[
 \lim_{n\to\infty}\frac{\log L_n^\pm}{\log n}
 =\lim_{n\to\infty}\frac{\log\mathbb E L_n^\pm}{\log n}
 =\gamma\quad\text{almost surely}.
\]
Almost surely $\gamma$ is the maximum of either the Hausdorff or the upper Minkowski dimensions of time sets on which Brownian motion with covariance $\Sigma$ is strictly or weakly increasing. One compact strictly increasing restriction attains both maxima. The cell counts satisfy
\[
 \frac{\log_2 a_m}{m}=\gamma+O_\Sigma\left(\frac{\log m}{m}\right).
\]
The same error holds with $a_m$ replaced by the expected strict or weak optimum on just the $2^m$ integer Gaussian samples. The implied constant and starting scale are not specified.

If the increments have a finite exponential moment in a neighborhood of zero, including the case of simple symmetric walk, we obtain the stronger conclusion
\[
 \log L_n^\pm=\gamma\log n+O_{\rm law}(\log\log n)
 \qquad\text{almost surely for all sufficiently large }n,
\]
and likewise for the logarithm of the expectation.
\end{theorem}

\begin{theorem}
Almost surely one can choose a compact maximizing set on which each
coordinate image has Hausdorff dimension $2\gamma$. For any fixed
nondecreasing $\psi\colon[1,\infty)\to[1,\infty)$ tending to infinity,
one can almost surely choose such a set so that, for $s<t$ in it and
$h=t-s$,
\[
 c\sqrt h/\psi(1/h)\le\min_i(B_i(t)-B_i(s))
 \le\|B(t)-B(s)\|\le C\sqrt h\,\psi(1/h)
\]
for some $0<c\le C<\infty$.
\end{theorem}

\begin{theorem}
Let $K\subset\mathbb R^d$ be a fixed closed convex pointed cone with
nonempty interior. Write $x\le_K y$ if $y-x\in K$ and $x<_K y$ if
$y-x\in\operatorname{int} K$. Define $\gamma_K(\Sigma)$ by the same
dyadic cell count using $\le_K$. Theorems~1.1 and~1.2 hold for these
orders with $\gamma_K(\Sigma)$ in place of $\gamma$. In Theorem~1.2
replace the smallest coordinate increase by the distance from
$B(t)-B(s)$ to $K^c$, and each coordinate projection by any fixed
linear functional strictly positive on $K\setminus\{0\}$.
On compact sets of positive definite covariances $\gamma_K$ has modulus
$O(\sqrt{\delta\log(1/\delta)})$ in operator norm as $\delta\downarrow0$.
\end{theorem}

For identity covariance in the plane, the greedy construction gives a
walk lower bound of order $n^{1/3}$ under a $2+\eta$ moment assumption
\cite[Theorem 3]{ref1} and a compact Brownian restriction of dimension
at least $1/3$ \cite[Theorem 1.7]{ref3}. In higher dimensions the
same construction gives a positive lower exponent for simple walk
and standard Brownian motion, determined by the tail of the first entrance time into the positive orthant
\cite[Section 4]{ref1}, \cite[Remark 7.8]{ref3}. Comparison with a single
coordinate gives an upper exponent $1/2$ in every dimension
\cite[Section 4]{ref1}, \cite[Theorem 1.2]{ref2}, \cite[Corollary 1.4]{ref3}.
Even in dimension one the logarithmic factor can depend on the law
and the treatment of ties~\cite{Walks}.

Positive diagonal rescaling preserves all counts. Thus
$\gamma(D\Sigma D)=\gamma(\Sigma)$ for any positive diagonal $D$.
The simple walk has covariance $I_d/d$ and hence exponent $\gamma(I_d)$.
The planar companion~\cite{Planar} gives $1/3<\gamma(I_2)<1/2$,
improving on the greedy exponent. A separate
\href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/projects/monotone-subsequences-of-walks/supporting/walks/high.md}{argument in the archive}~\cite{Archive}
gives $d\gamma(I_d)\to1$, answering the question about $C_d\to0$.
Neither estimate is used here.

The exact values in fixed dimensions and sharp factors below the
power scale remain open. The passage from weak to strict inequalities
is the main obstruction to a lower bound. We first spread out a
Gaussian chain by a small shear, then control the effect of removing
that shear using independent Haar coefficients. Finally we concatenate
chains on different scales. This last step requires good subblocks
simultaneously in all coarse blocks, since a maximizing coarse chain
can depend on the entire path.

\Needspace{10\baselineskip}
\section*{Part I. Brownian counts and the upper bound}
\setcounter{section}{0}
\renewcommand{\theHsection}{I.\arabic{section}}
\renewcommand{\thesection}{I.\arabic{section}}

In this part write $\gamma_d=\gamma(\Sigma)$, and let $L_n=L_n^+$.
The closed cells allow repeated common endpoints. Consequently
$\{f:A_m(f)\ge r\}$ is closed in the uniform topology. Indeed we
can pass to a subsequence with the same cells and take limits of
all witness times by compactness.

\section{Counting over two resolutions}

We recall the stopping argument for either count $Z=A_m(B)$ or $L_n$. Scan successive cells (or indices) and stop when the prefix count first reaches $u=\lceil2\mathbb E Z\rceil$. This occurs with probability at most one half, and the count then equals $u$ since a single additional cell or index adds at most one. Conditional on the stopping index and the past, the count on the remaining cells is stochastically bounded by a fresh copy of the full count, by translation invariance and independent increments. This applies also to a shared boundary since the remaining count uses only relative displacements. The full count is bounded by the sum of the two counts. Induction therefore gives $\Pr(Z\ge ju)\le2^{-j}$. In particular
\[
 \|Z\|_2\le C\mathbb E Z,\qquad
 \left\|\max_{1\le i\le 2^k} Z_i\right\|_2\le C(k+1)\mathbb E Z               \tag{I.1}
\]
for arbitrary copies $Z_i$, by summing the union bound $\min(1,2^{k-j})$.

Every chain on the grid of level $k+m$ meets at most $A_k(B)$ coarse cells, assigning fine cells to their unique dyadic parents. Within each coarse cell its count is at most that cell's level-$m$ count, distributed as $A_m(B)$ by Brownian scaling. By Cauchy–Schwarz and (I.1),
\[
 a_{k+m}\le C_0(k+1)a_k a_m .                                              \tag{I.2}
\]
Taking logarithms and iterating for fixed $k\ge1$ gives
\[
 \limsup_{m\to\infty}\frac{\log_2 a_m}m
 \le \frac{\log_2(C_0(k+1)a_k)}k.
\]
Now take the lower limit in $k$. This proves existence of $\gamma_d$, also given by the infimum of the right side over $k\ge1$. Markov's inequality and Borel–Cantelli give $\limsup_m m^{-1}\log_2 A_m(B)\le\gamma_d$ almost surely. Every increasing restriction meets at most $A_m(B)$ cells, giving the simultaneous upper Minkowski bound.

\section{A compact restriction attaining the exponent}

The case $\gamma_d=0$ is immediate. Otherwise choose $\beta_j\uparrow\gamma_d$ strictly below it. Pick strictly increasing $m_j$ at which $a_m2^{-\beta_jm}$ attains a running maximum. This is possible since the sequence tends to infinity for each fixed $j$. For $m=m_j$,
\[
 a_{m-k}\le2^{-\beta_j k}a_m\qquad(0\le k\le m).
\]
By (I.1) and Paley–Zygmund, $A_m(B)\ge a_m/2$ with probability at least an absolute $c>0$. Simultaneously, with probability at least $1-c/2$, for every $0\le k\le m$ every level-$k$ cell has local count at resolution $m$ at most $C(k+1)a_{m-k}$. Indeed the geometric tail above gives a union bound summable in $k$ with sum at most $c/2$ for large $C$.

Both properties thus occur for infinitely many $j$ with probability at least $c/2$, by the limsup inequality for events. On any such path, take a maximizing chain for each of those $m_j$ and place equal mass on its witnesses, with multiplicity. For $k\le m_j$ every open interval of length $2^{-k}$ receives mass at most
\[
 6C(k+1)2^{-\beta_j k}.
\]
It intersects at most three closed level-$k$ cells and each witness is assigned to its fine cell's level-$k$ ancestor. Pass along a weakly convergent subsequence of measures on $[0,1]$. Portmanteau for open intervals gives the same bound for the limit with $\gamma_d$ in place of $\beta_j$, for every $k$. Therefore its compact support has Hausdorff dimension at least $\gamma_d$ by the mass distribution principle applied at every exponent below $\gamma_d$. The path is increasing on the support. Indeed any two distinct support times admit disjoint ordered open neighborhoods of arbitrarily small diameter. Both neighborhoods eventually contain witnesses, so continuity gives the comparison. This reasoning is pathwise and requires no measurable selection of maximizing chains.

Apply this positive-probability limsup event separately to rescaled Brownian increments on countably many disjoint deterministic intervals in $[0,1]$. Independence gives almost sure attainment. The lower Minkowski dimension of this compact set satisfies $\dim_{\rm H}\le\underline{\dim}_{\rm M}$. Consequently $\liminf_m m^{-1}\log_2 A_m(B)\ge\gamma_d$, completing the Brownian assertion.

\section{Transfer to walks}

Write $b_m=\mathbb E L_{2^m}$. For fixed $k$ divide $2^{m+k}$ observations into $2^k$ blocks of $2^m$ consecutive indices. Let $W_{m+k}$ be the polygonal interpolation of $2^{-(m+k)/2}S_i$ at times $i/2^{m+k}$, including the final endpoint. Every discrete chain visits at most $A_k(W_{m+k})$ blocks and its count in any one block is at most that block's discrete count. Cauchy–Schwarz and (I.1) give
\[
 b_{m+k}\le C(k+1)\|A_k(W_{m+k})\|_2 b_m.
\]
By Donsker's theorem and Portmanteau for the bounded upper semicontinuous functional $A_k^2$,
\[
 \limsup_{m\to\infty}\|A_k(W_{m+k})\|_2
 \le \|A_k(B)\|_2\le C a_k .
\]
For each fixed $k$ the bound $b_{m+k}\le C_1(k+1)a_k b_m$ thus holds for all sufficiently large $m$, with an absolute $C_1$. Iterate as in (I.2) and send $k\to\infty$ to obtain $\limsup_m m^{-1}\log_2 b_m\le\gamma_d$. Monotonicity transfers this to all sizes. Markov's inequality and Borel–Cantelli on dyadic sizes, followed by monotonicity again, prove the almost sure upper bound.

\section{Typical sizes from disjoint intervals}

For either sequence $Z_m=A_m(B)$ or $Z_m=L_{2^m}$, suppose $m^{-1}\log_2\mathbb E Z_m\to\alpha$. Then $m^{-1}\log_2 Z_m\to\alpha$ almost surely, hence also in probability. Indeed the upper bound follows from Markov and Borel–Cantelli as before. For the lower bound, take $k=\lceil\sqrt m\rceil$. On $2^k$ disjoint time blocks, the local counts at the given resolution are independent copies of $Z_{m-k}$, by Brownian scaling or stationary independent increments of the walk. The full count dominates every local count. By (I.1) and Paley–Zygmund the probability that none reaches $\mathbb E Z_{m-k}/2$ is at most $(1-c)^{2^k}$ for an absolute $c>0$. This is summable, proving the assertion. For walks, monotonicity extends it from dyadic lengths to all lengths.

\Needspace{10\baselineskip}
\section*{Part II. Strict gaps in a standard Gaussian walk}
\setcounter{section}{0}
\renewcommand{\theHsection}{II.\arabic{section}}
\renewcommand{\thesection}{II.\arabic{section}}

\begin{gaplemma}[Strict Gaussian gaps] Let $d\ge2$ be fixed, $N=2^m$, and let $B$ be standard Brownian motion in $\mathbb R^d$ on $[0,N]$. As above, $a_m$ is the expected maximal number of unit cells $[j,j+1]$ in which one may choose a witness each in order, giving a coordinatewise nondecreasing chain. For all sufficiently large $m$, with probability bounded below by an absolute positive constant, the integer samples $B(0),\ldots,B(N-1)$ have a chain of length at least
\[
 c_d a_m/m^{12}
\]
whose consecutive values increase by at least $m^2/2$ in \emph{each} coordinate.

\end{gaplemma}
\section{Thinning and shearing}

With probability $1-O_d(N^{-3})$, all the following hold.

\begin{enumerate}
\item On every unit cell the displacement from its start has sup norm at most $C_d\sqrt m$.
\item All sample positions have sup norm at most $N$.
\item Every square of side $m^5$ in the regular grid of the first two spatial coordinates contains at most $C m^{12}$ projected sample positions counted with multiplicity.
\end{enumerate}

The first two bounds follow from the reflection principle and Gaussian tails. For the third, at most $O(N^2)$ squares meet the bounding box in item 2. For each fixed square, starting at an arbitrary point, the expected visit count in $N$ samples is at most
\[
 1+\sum_{j=1}^{N-1}\min(1,m^{10}/(2\pi j))\le C_0 m^{11}
\]
by the planar Gaussian density. Hence the probability of at least $k\lceil2C_0m^{11}\rceil$ visits is at most $2^{-k}$ by stopping after successive groups of $\lceil2C_0m^{11}\rceil$ visits and using the Markov property. A union bound with $k=8m$ suffices.

On this event take a maximizing chain of witnesses and retain the first one, then the first subsequent one at sup distance at least $m^5$ from the last retained one, continuing greedily. Each retained point accounts for at most $C' m^{12}$ witnesses including itself. Indeed, their corresponding distinct integer cell starts project into a square of side at most $3m^5$ by item 1, which meets at most a constant number of grid squares from item 3.

Let $T_s=I+s\mathbf1\mathbf1^\top$ for $0\le s\le m^{-3}$. For $s=m^{-3}$, each retained difference has nonnegative coordinates and one at least $m^5$, so after applying $T_s$ all its coordinates are at least $m^2$. Replacing each retained point by the sample at the beginning of its cell costs only $O_d(\sqrt m)$ in each difference. Write $F$ for the maximal length on integer samples with coordinate gaps at least $m^2/2$. In particular
\[
 \mathbb E F(T_{m^{-3}}B)\ge c_d a_m/m^{12},
\]
using the bound $N$ on the original witness count on the exceptional event and $a_m\ge1$.

\section{Removing the shear}

Put $f(s)=\mathbb E F(T_s B)$. We show $|f'(s)|\le C_d m^2 f(s)$ throughout the indicated range. Regard the sampled path as cumulative sums of $N$ increments (including an unused last increment). Apply the orthogonal Haar transform in the time variable to these increments. Under the law of $T_s B$ the resulting vectors $Z_\nu$ are independent centered Gaussians of covariance $T_s^2$. The transform consists of the normalized constant vector and one normalized wavelet on each nonsingleton dyadic block of increments, constant with opposite signs on its two halves and zero elsewhere.

For each coefficient let $D_\nu$ be the derivative in $s$ of the log density of $Z_\nu$. With $e=\mathbf1/\sqrt d$,
\[
 D_\nu=\frac d{1+ds}\left(\frac{\langle Z_\nu,e\rangle^2}{(1+ds)^2}-1\right).
\]
It is centered and has a uniform exponential tail for fixed $d$. Differentiation of this finite product density under the integral, valid by Gaussian domination since $F\le N$, gives
\[
 f'(s)=\sum_\nu \mathbb E_s[F D_\nu].
\]
For a wavelet on the increments from time $l$ through time $r$ (that is, increments numbered $l+1,\ldots,r$), changing the coefficient affects sample positions only at indices $l<j<r$, by zero sum. Let $F_\nu$ be the optimum avoiding those interior indices. For the constant coefficient set $F_\nu=0$. In each case $F_\nu$ is independent of $Z_\nu$, so we may replace $F$ by $F-F_\nu$ in this summand. For one common maximizing chain, $0\le F-F_\nu$ is at most the number of its deleted indices, since deleting entries preserves the gap condition. Thus in each of the $m$ wavelet levels,
\[
 \sum_{\nu\text{ in level}}(F-F_\nu)\le F
\]
pointwise by disjointness. The constant coefficient costs one further level.

Consequently $|f'(s)|\le(m+1)\mathbb E_s[F\max_\nu |D_\nu|]$. The maximum has tail at most $C_d N e^{-c_d t}$ at $t>0$. Splitting at a sufficiently large $C'_d m$, using $F\le N$ above that point and $f(s)\ge1$, gives the asserted derivative estimate. Integration to $m^{-3}$ loses a factor of at most $\exp(C_d/m)$. Hence $f(0)\ge c'_d a_m/m^{12}$.

Finally $F$ has the same geometric upper tail in units of its mean as the weak chain count. Stop at the first prefix reaching $u=\lceil2 f(0)\rceil$, which occurs by the horizon with probability at most one half. The remaining count is bounded stochastically by a fresh copy since the criterion is translation invariant and increments are independent. Subadditivity gives $\Pr(F\ge ku)\le2^{-k}$. Thus $\mathbb E F^2\le C f(0)^2$, and the lemma follows by Paley–Zygmund.

\Needspace{10\baselineskip}
\section*{Part III. Transfer and attainment}
\setcounter{section}{0}
\renewcommand{\theHsection}{III.\arabic{section}}
\renewcommand{\thesection}{III.\arabic{section}}

\section{Inputs and covariance}

The counting, dimension, upper transfer and disjoint-interval arguments in Part I apply verbatim with Brownian covariance $\Sigma$ and the corresponding walk limit. They use independent increments, scaling and the functional CLT. In particular with $b_j^\pm=\mathbb E L_{2^j}^\pm$,
\[
 \limsup_{j\to\infty}j^{-1}\log_2 b_j^+\le\gamma,\qquad
 a_m\ge 2^{m\gamma}/(C(m+1)).
 \tag{III.1}
\]
The second bound follows from the infimum formula there. Both discrete counts satisfy the same geometric tail estimate by the stopping argument, so the probability of reaching half the mean is bounded below by an absolute constant $c>0$.

Use the strict Gaussian gap lemma (Lemma~A) in Part II, writing $N=2^m$. For a Gaussian walk of covariance $\Sigma$ there is, with probability at least $p>0$, a chain of length at least $R_m=c_\Sigma a_m/m^{12}$ with all successive coordinate gaps at least $m^2/2$. Here and below $m$ is sufficiently large, $p$ is fixed, and we decrease $c_\Sigma$ as needed.

To check the lemma in this generality, the planar density bound acquires a factor $1/\sqrt{\det\Sigma_{[2]}}$ for the leading two-by-two submatrix, and the displacement constants depend on the marginal variances. With $A=\mathbf1\mathbf1^\top$ and $T_s=I+sA$, the independent Haar coefficients have covariance $T_s\Sigma T_s^\top$. Writing $Y=T_s^{-1}Z_\nu$, differentiation of the Gaussian log density gives
\[
 D_\nu=-\mathrm{tr}(T_s^{-1}A)+Y^\top\Sigma^{-1}T_s^{-1}A Y.
\]
This has mean zero and a uniform exponential tail since $Y$ has law $N(0,\Sigma)$ and $T_s^{-1}$ is bounded. The proof, including the expectation comparison for the gap optimum $F$, now applies with constants depending on $\Sigma$.

\section{Concatenating chains without conditioning on a coarse optimum}

Fix large $m$. Let $u=\lceil\log_2(Cm)\rceil$ with $C$ sufficiently large. Divide $2^{m+u+j}$ observations into $N$ blocks of length $M=2^{u+j}$. When $j$ is sufficiently large depending on $m$ and the increment law, with probability at least $p/2$ both of these events occur.

\begin{itemize}
\item The starting positions of the blocks admit a chain of length at least $R_m$ with all successive coordinate gaps greater than $m^2\sqrt M/4$.
\item Within every block the displacement from its start is less than $m\sqrt M$ in sup norm.
\end{itemize}

Indeed, after scaling by $\sqrt M$ the path on $[0,N]$ converges in law to Brownian motion of covariance $\Sigma$. For the limit the first event has probability at least $p$ by the lemma and the second fails with probability $O_d(N\exp(-c_\Sigma m^2))$ by reflection. Both required conditions are open on continuous paths, so the claim follows from the functional CLT. For Gaussian increments these bounds hold directly for all $j$.

Within each block there are $2^u$ disjoint consecutive subblocks of length $2^j$, with independent local counts. With probability at least $1-N(1-c)^{2^u}\ge1-p/4$, every block contains a subblock with strict count at least $b_j^-/2$. This event is required on \emph{all} blocks, so a union bound suffices even though the optimizing coarse chain depends on the whole path. On the intersection, concatenate the subblock chains in the selected blocks. The gap remaining between two consecutive blocks is positive in every coordinate since $m^2/4>2m$. Therefore
\[
 b_{m+u+j}^-\ge (p/8)R_m b_j^- .
\]
Iterating at fixed $m$ for all sufficiently large $j$ gives
\[
 \liminf_{j\to\infty}\frac{\log_2 b_j^-}j
 \ge \frac{\log_2 a_m-12\log_2 m-O_\Sigma(1)}{m+u}.
 \tag{III.2}
\]
Sending $m$ to infinity and using (III.1) proves the expectation limits. The disjoint-interval argument in Part I proves almost sure convergence. Since the left side in (III.2) is now known to equal $\gamma\le1$, we obtain
\[
 \frac{2^{m\gamma}}{C(m+1)}\le a_m\le C_\Sigma m^{13}2^{m\gamma}.
 \tag{III.3}
\]
For the Gaussian integer counts the lower bound follows up to a further factor $O_\Sigma(m^{12})$ from the strict gap lemma and the upper bound follows from inclusion in the Brownian cells.

\section{A polylogarithmic factor with exponential moments}

Zaitsev's strong approximation~\cite[Corollary 2, p.~110]{ref4},
from~\cite{Z98}, gives an infinite coupling with Gaussian summands
of the same covariance and error $O(\log n)$ almost surely under the
exponential moment hypothesis. With probability tending to one the maximum error in sup norm between $S_j$ and the Gaussian walk $B(j)$ through $N$ is at most $m^{3/2}$, since it is almost surely $O(\log N)$. Thus the strict gap event still yields a strict walk chain with probability at least $p/2$ for large $m$. This gives $b_m^-\gg_\Sigma a_m/m^{12}$.

For the converse use the same coupling and the high-probability planar occupancy event in the gap lemma. Start from any maximizing weak chain of the walk. Greedily thin it so consecutive retained positions are at sup distance at least $m^5$, as in that lemma. The loss is at most a factor $C_\Sigma m^{12}$ since each discarded group lies within sup distance $m^5+2m^{3/2}$ of its retained center in the first two Gaussian coordinates. Apply $T_{m^{-3}}$ to the retained walk positions to produce gaps at least $m^2$. The corresponding sheared Gaussian positions then have gaps at least $m^2/2$ for large $m$. Thus on this event
\[
 L_N^+\le C_\Sigma m^{12} F(T_{m^{-3}}B).
\]
The event intersects $\{L_N^+\ge b_m^+/2\}$ with probability at least $c/2$. Taking expectations and using the Haar comparison in the lemma gives
\[
 b_m^+\ll_\Sigma m^{12}\mathbb E F(T_{m^{-3}}B)
 \ll_\Sigma m^{12}\mathbb E F(B)\le C_\Sigma m^{12} a_m .
\]
This use of the positive-probability intersection requires no quantitative tail in the coupling. Combining with (III.3) proves the expectation estimate.

Finally Markov's inequality at $m^2 b_m^+$ gives the eventual almost sure upper bound on dyadic sizes. For the lower bound take $2^{\lceil\log_2 m\rceil}$ disjoint equal blocks within $N$ observations. Except with probability at most $(1-c)^m$, some local strict count reaches half the corresponding mean. The loss in the power term from reducing the length by a factor at most $2m$ is polynomial in $m$. Borel–Cantelli and monotonicity finish the proof for all sizes.

\section{A compact strictly increasing restriction attaining the dimension}

In fact a single compact set of dimension $\gamma$ can be chosen on which \emph{every} coordinate is strictly increasing. If $\gamma=0$, a singleton suffices. Otherwise put $m_i=m_0+\lceil\log_2(i+1)\rceil$ for $i\ge1$, with $m_0$ sufficiently large. At level $i$ use the coarse Brownian conditions above with $m=m_i$, and let $u_i=\lceil\log_2(Cm_i)\rceil$. Each parent interval is divided into $2^{m_i}$ equal blocks, each further divided into $2^{u_i}$ equal subintervals. Rescale time and space so that the blocks have unit length and the path has covariance $\Sigma$ per time unit. Require that their starts admit a chain as above with gaps greater than $m_i^2/4$, and that the path stays within $m_i$ of the start throughout each block. This has probability at least $p/2$. Consequently all paths in successive selected blocks are strictly ordered.

Demand a tree through a prescribed finite depth, placing one successful subinterval in each of
\[
 k_i=\lfloor R_{m_i}/2\rfloor
\]
nonconsecutive blocks of the coarse chain (take alternate members). By (III.3), $k_i\ge2$ for large $m_0$. The probability of success is at least $p/4$ at every level by backwards induction, starting with trivial success at the leaves. Indeed the descendant tests depend only on relative increments in the respective subintervals. The probability that some block lacks a successful subinterval is at most
\[
 2^{m_i}(1-p/4)^{2^{u_i}}\le p/4
\]
on increasing $C$ if necessary. No independence with the parent test is used. The events decrease with depth and finite branching gives an infinite tree with probability at least $p/4$.

Its compact limit set is strictly ordered by the first split of any two distinct times. Give equal mass to the children at every split. Level $j$ intervals have length $\ell_j=2^{-\sum_{i\le j}(m_i+u_i)}$ and mass $1/\prod_{i\le j}k_i$. Since $\log_2 k_i=\gamma m_i+O_\Sigma(\log m_i)$ and $m_{j+1}=o(\log(1/\ell_j))$, for each $\beta<\gamma$ this mass is $O_\beta(\ell_{j+1}^\beta)$. An interval of length between $\ell_{j+1}$ and $\ell_j$ meets at most three level $j$ intervals. The mass distribution principle gives dimension at least $\gamma$, and the weak upper bound gives equality. Independent attempts on countably many disjoint deterministic intervals give attainment almost surely.

There is also a quantitative separation on the constructed set. For two times $s<t$ first split at level $i$, every coordinate increases by at least $(m_i^2/4-2m_i)\sqrt{\ell_{i-1}/2^{m_i}}$ in the unit-interval construction, with $\ell_0=1$. Since $t-s\le\ell_{i-1}$, $2^{m_i}=O_{m_0}(i+1)$ and $i\ll 1+\log(1/(t-s))$, this is
\[
 \gg \sqrt{(t-s)/\log(e/(t-s))}.
\]
Rescaling to a successful smaller interval preserves this lower bound. Thus projection onto each individual Brownian coordinate maps this set to a subset of the line of Hausdorff dimension $2\gamma$, by the lower bound and Brownian Hölder continuity of every exponent below $1/2$.

\section{Cone orders and continuity}

These conclusions extend to order by a fixed closed convex pointed cone $K\subset\mathbb R^d$ with nonempty interior. Weak order means that the difference belongs to $K$, and strict order means it belongs to its interior. In the separation estimate replace the smallest coordinate increase by the Euclidean distance of the difference from $K^c$. In the projection conclusion use a linear functional strictly positive on $K\setminus\{0\}$. Here are the details of the changes.

There is a unit vector $v$ in the interior of both $K$ and its dual. Indeed the compact convex hull of $K\cap S^{d-1}$ excludes zero by pointedness. Its point $z$ of minimum norm satisfies $z\cdot x\ge\|z\|^2$ on the spherical section. Perturb $z$ slightly towards an interior point of $K$ and normalize. Consequently for $x\in K$ the map $T_s=I+s vv^\top$ satisfies
\[
 \mathrm{dist}(T_s x,K^c)\ge c_K s\|x\| .
\]
This follows by adding to $x$ a ball about $s(v\cdot x)v$ contained in $K$. Margins add under addition of increments by the same ball argument, so deletion preserves any fixed gap requirement.

The weak closed condition gives upper semicontinuity and the compact support comparison exactly as before. Thin using Euclidean distance $m^5$ and the same planar occupancy estimate. With $A=vv^\top$ the displayed score formula above still applies. Use gap threshold $c_Km^2/2$ after absorbing the rounding error, and halve it for the open CLT event. All block oscillation and coupling errors are $o(m^2)$ in Euclidean norm in the units of the respective arguments. These changes give (III.1)–(III.3), both walk estimates and the strictly ordered compact construction. For the projection statement, any fixed functional in the interior of the dual is bounded below on $K$ by a positive constant times the norm, which dominates the margin.

Finally $\gamma_K(\Sigma)$ is continuous on positive definite matrices. In fact on any compact subset there, all constants of the Gaussian argument can be taken uniform by upper and lower eigenvalue bounds. This includes (III.2) by using Gaussian walks, for which the block comparison holds at every scale. Join two covariances a distance $\delta$ apart in operator norm by a straight segment, whose eigenvalues retain the bounds. For the expected weak integer optimum $g_m$ the Haar argument gives
\[
 |\log g_m(\Sigma_1)-\log g_m(\Sigma_2)|\ll \delta m^2 .
\]
Indeed, for covariance $V$ and derivative $H$ along the segment, the score of one Gaussian coefficient $Z$ is
$(Z^\top V^{-1}HV^{-1}Z-\mathrm{tr}(V^{-1}H))/2$.
It has exponential tails at scale $\delta$ and the same deletion inequality holds for the weak optimum. The finite estimate for $g_m$ now bounds the difference of the exponents by $O(\delta m+(\log m)/m)$. Taking $m$ of order $\sqrt{\log(1/\delta)/\delta}$ gives a modulus $O(\sqrt{\delta\log(1/\delta)})$ as $\delta\downarrow0$.

\section{Arbitrarily slow losses on the compact set}

In the construction above the logarithmic loss in the lower modulus can be made arbitrarily slow, with the same control on the upper modulus. For any fixed nondecreasing function $\psi:[1,\infty)\to[1,\infty)$ tending to infinity, almost surely there is a compact attainer $E$ such that for $s<t$ in $E$ and $h=t-s$,
\[
 c\sqrt h/\psi(1/h)\le\mathrm{dist}(B(t)-B(s),K^c)
 \le\|B(t)-B(s)\|\le C\sqrt h\,\psi(1/h).
\]
Choose $m_i\to\infty$ sufficiently slowly that $m_0\le m_i\le m_0+\sqrt i$ and $2^{m_i/2}\le\psi(2^{i-1})$ eventually. The mass argument still applies since $m_{j+1}=o(j)$. On each parent also impose an oscillation bound $C_0$ times the square root of the parent length. By Brownian scaling take $C_0$ large enough to reduce the success probability by at most $p/8$ and increase the subtrial constant to make failure of the descendant test at most $p/8$. Thus the induction still works. At the first split in a parent of length $L$, nonconsecutive blocks give $L/2^{m_i}\le h\le L\le 2^{1-i}$. The margin is at least a constant times $\sqrt{L/2^{m_i}}$ and the oscillation at most $C_0\sqrt L$, giving the two bounds after absorbing finitely many early levels into the constants. The final rescaling to a smaller successful interval only increases the allowable factor $\psi(1/h)$.
In particular we can first replace $\psi(u)$ by
$\min\{\psi(u),\sqrt{\log(eu)}\}$, which still diverges. The lower
bound then also implies the projection dimension assertion by the
argument of Section~III.4.

%% file: references.tex
\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
For coordinatewise order, Lean verifies the common exponent for both dimensions, compact attainment, the Gaussian approximation rate and the exponential-moment refinement. The latter uses \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/projects/monotone-subsequences-of-walks/supporting/walks/finite-replacement.md}{finite Gaussian replacement} in place of Zaitsev's strong approximation. Lean also verifies that one compact maximizing set can realize dimension $2\gamma$ in every coordinate projection and satisfy both bounds with any prescribed slowly diverging loss. It proves continuity of the exponent in the covariance. The formalization also gives the separate high-dimensional limit. The supplement extends the walk and dimension results to the cones of Theorem~1.3, including the two-sided bounds and the dimension of every strictly positive projection on the same maximizing set. For a fixed cone it gives the stated modulus of continuity and, in fact, Lipschitz continuity on compact sets of positive definite covariances.

The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/682b80e6f2c2f95368464be624980ffa607f5592/formalization/P5d-COORDINATES.md}{supplementary notes} describe the verification of the compact-set and continuity results, added after the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/projects/monotone-subsequences-of-walks/p5d-fixed-covariance.md}{archived proof}~\cite{Archive}.

The accompanying package contains 260 Lean source files.

\kiwideclarations{Archive}{the coordinate and cone results described above}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}